\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[final,hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{
 pdftitle={Learning monotone decision trees with hidden DNF and CNF gates},
 pdfauthor={Nazeeh Abdul-Hadi},
 pdfsubject={Learning with membership queries under the uniform distribution},
 pdfkeywords={Decision trees, monotone Boolean functions, composition, certificates}}
\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\eps}{\varepsilon}
\newcommand{\bits}{\{0,1\}}
\newcommand{\vol}{\mathcal B}
\newcommand{\EE}{\mathbb E}
\newcommand{\terms}{\mathcal P}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\del}[1]{\setminus\{#1\}}
\newcommand{\class}{\mathcal A}
\title[Hidden DNF and CNF gates]{Learning monotone decision trees\\with hidden DNF and CNF gates}
\author{Nazeeh Abdul-Hadi}
\date{}

\begin{document}

\begin{abstract}
We study increasing Boolean functions with an unknown decision tree
of at most $s$ leaves. A hidden expression may use monotone
$k$-DNF and $k$-CNF gates of arbitrary arity, arbitrary increasing
gates of logarithmic arity, disjoint substitutions and tests of
dominant variables. The two branches of a test may share variables.
For fixed $k$ we recover an exact expression from membership queries
in polynomial time. A set of inputs at a width gate may be marked
if every fixing of the other inputs leaves at most one marked
input relevant. We count passages through unmarked inputs. For a
bounded count along every dependency path we obtain a
deterministic polynomial-time proper learner under the uniform
distribution. Neither the marks nor the expression are given.
For a nonconstant monotone $k$-DNF applied to disjoint nonconstant
increasing functions, we bound a sum of products over its minimal
negative certificates by $2k$ times the minimum number of two-leaf
subtrees of the composition. The constant is sharp. This
bound allows the learner to defer a choice among several
expensive inputs through arbitrarily many successive gates. The general monotone target problem remains open.
\end{abstract}
\maketitle

\section{Introduction}

Let $f\colon\bits^n\to\bits$ be increasing in the coordinatewise
order. We have access to membership queries, each returning $f(x)$
at a point of our choice. An integer $s\ge1$ bounds the number of
leaves of some exact decision tree for $f$. We are given $n,s$ and
a rational $0<\eps<1$. The desired output is a single decision tree
$T$, with ordinary variable tests and bit labels, satisfying
\[
              \Pr_{X\text{ uniform on }\bits^n}[T(X)\ne f(X)]\le\eps .
\]
The tree can have more than $s$ leaves and need not itself be
increasing. This is the monotone target milestone in the problem
of Blanc, Lange, Qiao and Tan \cite[Section~4]{BLQTopen}, with
weakly proper output. The results below are deterministic.
All logarithms are binary. We allow polynomial time for reading
the parameters and doing arithmetic on their encodings.

A monotone $k$-DNF is a disjunction of conjunctions of at most $k$
unnegated variables each. Interchanging disjunction and conjunction
gives a monotone $k$-CNF. These descriptions allow very many
inputs. Even for $k=2$, take an arbitrary graph and ask whether
the set of selected vertices contains an edge. None of the inputs
need be interchangeable. Substituting another such function for a
vertex can destroy the width bound, and a sequence of substitutions
can destroy it for both signs.

\subsection{The promise}

Call a variable $i$ \emph{dominant} if replacing $01$ by $10$ on
the ordered pair $(i,j)$ cannot decrease the value, for every
$j\ne i$ and every assignment of the remaining variables. Fix
integers $d,k\ge2$.

\begin{definition}\label{def:syntax}
An expression in $\class_{d,k}$ is built using the following rules.
It represents an increasing Boolean function.
\begin{enumerate}
\item An increasing gate of arity at most $d$ is allowed. We call it
a small gate. Constants and literals are included.
\item A monotone $k$-DNF or $k$-CNF of arbitrary arity is allowed.
We call an application of this rule a width gate.
\item Substitute an expression into one input of another expression.
The inserted variables are disjoint from the remaining outer
variables.
\item Test a dominant variable, giving an expression for each of its
two cofactors. Both branches can use the same remaining variables.
\end{enumerate}
We allow renaming and unused variables. We call a gate used directly
in the first two rules a \emph{bare} gate. Only its relevant inputs
need be specified. We may use the small gate rule whenever it applies.
\end{definition}

The dominance condition is on the positions of the expression
where the rule is applied. Upon substitution a position can stand
for a whole block of variables. In particular, positive weighted
thresholds of unbounded arity are available without the width rule.
One can test an input of greatest weight and continue on the two
residual thresholds.

\begin{definition}\label{def:height}
At a width gate a set $T$ of inputs is \emph{admissible} if
each assignment to the other inputs leaves a function on $T$
which is constant or a projection. In particular any singleton
or the empty set is admissible. Mark the positions of any one
admissible set at each width gate.
A dependency path through a gate goes to any one of its inputs.
At a test the path can end at the tested position or continue in
either cofactor. At a substitution, paths to the replaced input
are continued by paths through the inserted expression. Paths to
other outer inputs are unchanged. A passage through a width gate
costs one if the selected input is unmarked and zero otherwise.
All other steps are free. The \emph{height} is the maximum total
cost of an input path, with value zero if there are no paths.
\end{definition}

It suffices that a representation with the specified bounds exists.
In counting height we suppress constant and ignored pieces and
remove identity substitutions, including unary projections. At a test with two live cofactors a variable may
have paths through both. We maximize over these paths separately.

\begin{theorem}\label{th:main}
Assume $f$ has a representation in $\class_{d,k}$ of height at
most $h$. Put
\[
     D=4k(22+9\ceil{\log k}),\qquad
     L=3\bigl(9D^{(k-1)h}\ceil{\log s}+\ceil{\log(2/\eps)}\bigr).
\]
\begin{enumerate}
\item One can recover an exact expression and the minimal
certificates of both signs in time $2^{O(d)}\poly_k(n,s)$, using
only membership queries. This bound does not depend on $h$.
\item One can write a tree of error at most $\eps$ and depth at
most $L$ in time $2^{O(d+L)}\poly_k(n,s)$, with no additional
queries. In fact $(k-1)h$ may be replaced by the height attained
on the recovered expression, which is at most $(k-1)h$.
\end{enumerate}
The algorithm can use $d,k$. It needs neither the expression, the
marked positions, $h$, nor the witnessing tree.
\end{theorem}

Here and below $\poly_k$ denotes a polynomial for each fixed $k$.
Thus for fixed $k,h$ and $d=O(\log(2ns/\eps))$ the total running
time, including the output, is polynomial in $n,s,1/\eps$.
Even with $h=1$ a path may encounter arbitrarily many width
gates. Section~\ref{sec:family} gives examples with a polynomial
leaf bound where restricting the marking to one position per
gate would require unbounded height.

\subsection{Method}

There are three difficulties. First, intermediate expressions must
be found using only answers about the original target. We use the
provisional factorizations of \cite{Substitution}. At the end of a
recursive attempt we may have guessed a polarity and constructed
a small DNF for just part of a function. Its dual description can
be extremely large. We explain how to stop early and still produce
a new certificate of the original function. Second, a successful
factorization can differ substantially from the one giving the
promise. We assign a separate budget to each input and show that a
newly discovered block can be split off within these budgets. This
step uses the classical Three Modules Theorem.

Third, a small expression does not by itself give a small output
tree. Consider a composition
\[
                    F=g(J_1,\dots,J_m)
\]
on disjoint blocks, where every $J_i$ is increasing and nonconstant,
and $g$ is a nonconstant monotone $k$-DNF.
Let $V(F)$ be the minimum number of internal nodes with two leaf
children in an exact tree. With a directional version $U_0$
defined in Section~\ref{sec:measure}, we prove the sharp inequality
\begin{equation}\label{eq:main}
        \sum_{N\in\terms_0(g)} \prod_{i\in N} U_0(J_i)
                  \le 2kV(F)
\end{equation}
where $\terms_0(g)$ comprises the
minimal sets of zeros forcing output zero. This inequality compares
a sum over the logical gate to an arbitrary raw tree. That tree
may interleave probes of different blocks.

The learner predicts replies to actual tests. It also makes
integer payments towards evaluating entire blocks. A greedy rule
decreases the weight of the outstanding certificates. We hold the prices of marked
blocks in reserve. A block $J$ that remains relevant retains
a certificate carrying its price. The resulting bound on how
much can have been spent before the choice of $J$ allows this
step to be repeated at arbitrarily many levels. Finally, a single
cutoff on the number of raw tests turns the bound on wrong
predictions into a uniform error guarantee.

\subsection{Related work}

Blanc et al.\ \cite{BLQT} obtain an almost-polynomial proper learner.
For monotone targets it works from uniform examples and can return
an $s$-leaf tree. O'Donnell and Servedio \cite{OS} give a
polynomial-time learner at fixed accuracy with a different
hypothesis representation. The conditional result of Wang
\cite[Theorem~1.1]{Wang} concerns unrestricted targets. Its
reduction supplies no monotonicity promise.

Our starting point is the learner for disjoint substitution,
dominant tests and small gates in \cite{Substitution}. We recall
its interfaces and give the additional proofs for width gates.
The companion paper \cite{ReadOnce} constructs proper learners for
read-once formulas using the number of classes of interchangeable
inputs at a gate. A graph with distinct neighborhoods can require
linearly many classes. The interaction graph in \cite[Section~4]{Forgetting} joins
two inputs if a restriction can give their AND or OR. Our
admissible sets are its independent sets, as also follows from
the characterization there by prime certificates. The algorithm
in \cite{Forgetting} searches over restrictions representing
residual functions. We use independence to defer requests
within a composition. The older identification problems for
read-once threshold formulas and generalized bases are treated in
\cite{BHHK,BHH}. Here the output must be an ordinary tree and its
cost is compared with an independently promised tree.

We use two classical ideas in the recovery argument. The result
on overlapping blocks is the increasing case of the Three Modules
Theorem, discussed by Bioch \cite[Theorem~2]{Bioch} with attribution
to Ashenhurst and Singer. For incremental generation in hypergraphs
of bounded dimension see Boros, Gurvich, Elbassioni and
Khachiyan \cite{BGEK}. We give the link argument and the cap needed
here. For the distinction between decision tree rank and weighted
depth under composition see Dahiya and Mahajan \cite{DM}.
Allen et al.\ \cite{AHKU} study evaluation of monotone DNF under
expected testing costs. Our cost counts wrong predictions on a
path, with additional charges for requesting whole functions. We
will use it to write a tree with an explicit worst-case size bound.

\section{Recovering a hidden expression}\label{sec:recover}

We work on a set $I$ of remaining positions. For $b\in\bits$ and
$C\subseteq I$ its extremal point has value $b$ on $C$ and $1-b$
elsewhere. A \emph{term of sign $b$} is a minimal $C$ forcing
value $b$ when all its positions are set to $b$. Write
$\terms_b(f)$ for the family of such sets. By monotonicity one
tests forcing at the extremal point and minimality by trying
single deletions. Any point of value $b$ yields a term in at most
$|I|$ further queries by greedy deletion from its set of $b$'s.
Every relevant variable belongs to a term of each sign, as one
sees by shrinking both ends of an edge on which it is pivotal.

The two term lists together have size at most $s$, even after
restricting some coordinates. Indeed pruning an exact tree under
the restriction preserves the bound on its leaves. Points of opposite labels reach different leaves. If the
points of two distinct terms of the same sign reached one leaf,
the point of their intersection would reach it too, contradicting
minimality.

We use two elementary rules throughout.
\begin{enumerate}
\item After a restriction every residual term lifts to a term of
the same sign before the restriction, with exactly the same free
positions. Add all fixed positions of the term's sign and shrink.
No free position can be lost. In particular an upper bound on
term lengths of a given sign survives restriction.
\item In a composition on disjoint nonconstant blocks a term of
sign $b$ consists of a term of that sign of the outer gate, with
each of its inputs replaced by a term of the same sign of the
corresponding block. At the extremal point the set of blocks
giving $b$ must be minimal, since otherwise one could drop the
pins in a whole block. The within-block choice must also be
minimal. Conversely, loss of a single pin in such a union changes
a required block and hence the answer. The support of the union
specifies the contributing blocks uniquely.
\end{enumerate}
In particular a width gate is characterized by the length bound
$k$ on all terms of one specified sign. We call that sign its
orientation. The dual $f^\ast(x)=1-f(1-x)$ interchanges the signs.

\subsection{Using a tentative decomposition}

A nonempty block $M$ of the support is a \emph{module} if all
nonconstant sections obtained by fixing its exterior are identical.
Its common section $f_M$ exists by relevance. Each exterior
assignment gives either this section or a constant, so $f$ is the
substitution of $f_M$ in a quotient $f/M$. The quotient can be
realized by pinning all of $M$ but one position on a pivotal edge
of $f_M$. Both factors are thus restrictions up to renaming. A
\emph{proper} module here has size between two and $|I|-1$ on
the support $I$.

We recall precisely what is needed from the recovery procedure of
\cite[Sections~2--4]{Substitution}. A task is an actual restriction
of the oracle, with a set $K$ of verified terms. A proposed function
respects $K$ when those terms are minimal in it too. Enumerating
the terms of such a proposal gives a verifier. If a term fails to
force its label in the target, its extremal point gives a disagreement.
If the term has a redundant pin in the target, the point for the
deletion gives a disagreement. Shrinking either disagreement for the
target's sign preserves the disagreement, by monotonicity of the
proposal. We get a true term outside $K$. At most $s$ distinct
terms can pass. When every term passes, at every point the
proposal's answer is forced in the target.

Here is the general form of the recursion that we use.
\begin{lemma}[Recovery with a terminal procedure]\label{le:recover}
Suppose a restriction-closed class allows disjoint substitution
and dominant tests. For a live task on its support without proper
module or dominant variable and of arity greater than $d$, suppose a
procedure under the promise returns either an exact permissible
bare gate with its two complete lists or a true term outside $K$.
Then the procedure can be used at the terminal tasks of
\cite[Section~4]{Substitution}. The total number of calls to it is
polynomial in $n,s$. The other work takes
$2^{O(d)}\poly(n,s)$ time. The output is an exact expression
together with the lists. Every bare gate of arity exceeding $d$
in the output was obtained on such a terminal task.
\end{lemma}
\begin{proof}
We give the reduction to the cited procedure, including the points
where the promise is used. Start with $K=\varnothing$ at the root.
Constant and all-singleton cases are handled directly by testing a
constant, disjunction or conjunction respecting $K$. Disjunctions
and conjunctions are written with dominant tests. If the known
terms omit positions, provisionally pin those positions to zero.
Check that the known terms remain minimal. A failure lifts to a new
term since the projection of a known term is unchanged. After a
successful recursive call verify the extension ignoring the omitted
positions. Thereafter all positions in a continuing task occur in $K$.

For clarity, the block search of \cite[Section~3]{Substitution}
starts with each pair of positions. For a tentative block $M$ it
uses one known pivotal edge to form genuine restrictions for the
inner section and the outer representative $i$. For each term $C$
in $K$ write $A=C\cap M$ and $E=C\setminus M$. With the same sign
as $C$, project to $A$ inside and $E\cup\{i\}$ outside if
$A\ne\varnothing$. Otherwise use only $E$ outside. The projection
and forced-enlargement lemmas there have the following conclusions.
A failed minimality check enlarges $M$ by a position necessary in
every module containing it. A passing proper split gives true
projected terms, and any fresh term in a child lifts freshly.
Thus failure of every seed rules out any true proper module.
After two successful children, verify the substituted lists by the
preceding verifier. A passing split by itself does not certify a
module.

If no split passes, try every potential dominant $i$ on $K$.
A term $C$ omitting $i$ must still force its sign when replacing
any one member by $i$. This condition is necessary for both signs
and, on the complete lists, sufficient for dominance. A failed
comparison witnesses a positive term violating it by shrinking the
higher-valued point. For a passing $i$, send a known term of sign
$b$ containing $i$ to branch $b$ with $i$ deleted, and any other
term of that sign to branch $1-b$ unchanged. A new term at
$i=1-b$ lifts unchanged. At $i=b$, if a new term had a known lift
omitting $i$, replacing one of its pins by $i$ would contradict
minimality in the child. A known lift containing $i$ would have
been sent. Thus a new term lifts freshly. Two successful children
give complete lists by inserting the fixed pins of matching sign
and minimizing. An actual failure of dominance then gives a new term.

Only when neither step works is a gate requested. Up to arity $d$
use the table. Beyond $d$ use the stated procedure. Every oracle on
the way is a restriction, even if a guess was wrong. Thus the true
function of this terminal task satisfies the promise, which is the
only new hypothesis needed in place of the arity bound in
\cite[Proposition~4.2]{Substitution}.

Each fresh root term triggers a restart. There are at most $s$
restarts. In one attempt measure the work at a node by
\[
                 \mu(K)=\sum_{(b,C)\in K}\max\{0,|C|-1\}.
\]
The projection rules imply that the sum of the children's
measures is at most the parent's measure. Only tasks of positive measure recurse. There are at most
$ns$ such tasks per level, the depth is at most $n$, and the number
of children is at most two. The searches and verifications have the
claimed cost by the cited lemmas and the cap on term checks.
\end{proof}

\subsection{Capped generation of the other sign}

A transversal of a family of sets meets every member. The negative
terms of a monotone DNF are exactly the minimal transversals of its
positive terms. We will need only the beginning of this enumeration
when the DNF is false as a proposed description.

\begin{lemma}\label{le:links}
Given a family $\mathcal E$ of sets of size at most $k$ on $I$
and an integer $c\ge1$, one can output all its minimal transversals
or $c$ distinct ones, whichever is fewer, in time
$\poly_k(|I|,|\mathcal E|,c)$.
\end{lemma}
\begin{proof}
We describe a bounded version of incremental generation
\cite{BGEK}. Complementing a minimal transversal gives a maximal
independent set, where an independent set contains no whole edge.
If there is an empty edge there are no solutions, and if there are
no edges the empty set is the only minimal transversal. Otherwise
start with a greedily completed maximal independent set. Keep a
queue and suppress duplicates.

For a reached set $A$ and each $x\notin A$, form the link
\[
       \mathcal L=\{E\del{x}:x\in E\in\mathcal E,\
                                    E\subseteq A\cup\{x\}\}
\]
on $A$. For each minimal transversal $B$ of the link, extend
$(A\setminus B)\cup\{x\}$ greedily to a maximal independent set
$W$. The starting set is independent, since every possible new edge
through $x$ has lost a member. Each member of $B$ is necessary
to hit some link edge, and so cannot return in $W$. In particular
$A\setminus W=B$.

This search needs just one completion per $B$. For any desired
maximal independent set $T$ different from $A$, take $x\in T\setminus A$.
The set $A\setminus T$ hits the link by independence of $T$.
Choose a minimal transversal contained in it. Every resulting
completion retains $A\cap T$ and adds $x$. A reached set maximizing
the intersection with $T$ must therefore equal $T$ upon exhaustion.

Use the same cap $c$ in all recursive calls on links of edge size
at most $k-1$. If a link supplies $c$ transversals then the
corresponding $W$'s are distinct by $A\setminus W=B$. The parent
has reached its cap even if some of these sets were seen earlier.
At most $c|I|$ calls are needed at each instance, with polynomial
work per produced answer. Induction on $k$ gives the time bound.
\end{proof}

\begin{proposition}\label{pr:identify}
Part~{\rm(1)} of Theorem~\ref{th:main} holds.
\end{proposition}
\begin{proof}
The class is closed under restrictions. For a width gate use the
lifting rule, and for a substitution restrict its two factors,
pinning the representative if necessary. Dominance survives pins
outside the tested position. If it becomes irrelevant the remaining
function is constant, since a pivotal edge in another variable
would violate dominance. When it is pinned, pass to the appropriate
branch. In a reduced expression, a nontrivial substitution produces
a proper module. A unary live increasing function is a projection.
Consequently a terminal task of Lemma~\ref{le:recover} beyond arity
$d$ must reduce to a bare width gate.

Try the two orientations. Describe the positive one. If a known
positive term is too long, discard this orientation. Otherwise
enumerate all sets of size at most $k$ and test for positive terms.
This costs $O_k(n^{k+1})$ queries. Take their disjunction of
conjunctions. Each known negative term $C$ hits every edge of this
proposal. For each $i\in C$ require an edge meeting $C$ precisely
in $i$. If one is missing, $C$ is no longer minimal in the proposal,
so the positive orientation cannot describe the target. Discard it.
In the remaining case the proposal respects all of $K$.

Use Lemma~\ref{le:links} with $c=s+1$. Check the generated opposite
terms and the positive terms using the verifier. If the cap is
reached, at least one check must fail, providing a fresh term.
Otherwise the full lists are checked, with either exact success
or a fresh term. The negative orientation uses the dual target.
An orientation that really has the specified width cannot be
discarded. This supplies the required procedure.
\end{proof}

\section{Passing budgets through a change of expression}\label{sec:blocks}

An arbitrarily chosen proper module need not be displayed in
the original expression. It can even cut across a displayed
substitution. We give a test for admissibility,
recall the crossing rule and then prove
a version of factorization which tracks a separate budget for
each input.

\begin{lemma}\label{le:separated}
A set $T$ of inputs of an increasing gate is admissible exactly
when every term of either sign meets $T$ in at most one position.
Admissibility passes to the surviving marked positions upon
restriction.
\end{lemma}
\begin{proof}
If a term meets $T$ in two or more positions, fix the exterior
at its extremal point. The intersection remains minimal by the
single-deletion tests, so the resulting function is neither
constant nor a projection. Conversely, if every term meets $T$
in at most one position, then after pinning the other inputs
all residual terms have size at most one, by lifting. A live
increasing function with this property is a projection, since a
positive singleton and a negative singleton must coincide.
The same lifting argument proves the restriction assertion.
\end{proof}

\begin{lemma}[Three Modules Theorem, increasing case]\label{le:cross}
Let $S,M$ be modules of an increasing function on its support.
Suppose $X=S\cap M$, $Y=S\setminus M$ and $Z=M\setminus S$ are
all nonempty. Then $U=S\cup M$ is a module. Its function is
either the conjunction or the disjunction of three functions
on $X,Y,Z$ respectively, and $f_S,f_M$ use the same connective
on the corresponding two parts.
\end{lemma}
\begin{proof}
We include the argument for this case of \cite[Theorem~2]{Bioch}.
Write $m(x,y)=f_S(x,y)$ and $n(x,z)=f_M(x,z)$. Every variable
of each module is relevant to its function, since it is relevant
to $f$. Fix an assignment $e$ outside $U$. The section has two forms
\[
             P_z(m(x,y))=Q_y(n(x,z)),
\]
where the maps, depending also on $e$, are increasing unary maps.
If no $P_z$ is the identity the expression depends only on $z$.
No $Q_y$ can then be the identity, since $n$ uses $X$. The
expression must be constant. Thus for every active exterior
both families contain the identity.

Take $a$ for which $m(x,a)$ varies with $x$ and $c$ for which
$n(x,c)$ varies with $x$. Such choices exist independently of $e$.
For an active exterior, using an identity $P_z$ shows $Q_a$ is
the identity. Likewise $P_c$ is the identity. Hence
\[
 u(x)=m(x,a)=n(x,c),\qquad
 m(x,y)=Q_y(u(x)),\qquad n(x,z)=P_z(u(x)).
\]
Since $u$ takes both values, these equations determine the two
families independently of the active exterior. The union is a module.
The maps $P_z$ and $Q_y$ commute for every $z,y$, by the two forms
of its function. Each family has a constant member by relevance of
$Y,Z$. All constant members of both families have the same value,
since opposite constants do not commute. If the value is zero,
every map is conjunction with its value at one. If it is one,
every map is disjunction with its value at zero. This gives the
claimed factorization. The three factors are restrictions, by
setting the other two at their neutral values.
\end{proof}

For a bare width gate $g$ of orientation $b$, define
\[
       \lambda_i(g,b)=\max\{|C|-1:C\in\terms_b(g),\ i\in C\}
\]
on relevant positions $i$. Assign charge zero to each marked
position and $\lambda_i(g,b)$ to each other position. Small gates
and tests have zero charge. The \emph{input charge} of a variable
is the largest sum along any path to it. Thus substitution adds
the charge of the outer representative to the charge of each
inserted input. A test takes the maximum on each variable over
the branches using it, with zero for the tested position. These
charges are auxiliary quantities in a proof, not data required by
the learner.

\begin{lemma}\label{le:restrict}
Given expression bounds on the individual input charges, any
restriction has an expression obeying the same bounds on its
remaining relevant inputs.
\end{lemma}
\begin{proof}
At a width gate the lifting rule preserves each bound on
$\lambda_i$. Keep the surviving marks by Lemma~\ref{le:separated}.
If the remaining arity
permits a small gate one may use it instead. At a substitution
the inserted function may become constant or the outer function
may stop using it. Suppressing the unused part only removes charges.
Otherwise apply the additive rule. At a test, restrict the relevant
cofactors and take maxima, or retain just the chosen branch for a
fixed test. An irrelevant tested position after restriction gives
a constant, as in Proposition~\ref{pr:identify}. This proves the
claim by induction.
\end{proof}

\begin{lemma}[Factorization with input budgets]\label{le:pass}
Suppose a nonconstant $f$ has an expression with individual
charges at most $a_i$. Let $M$ be any module on the support.
There are expressions for $f/M$ and $f_M$ and an integer $t\ge0$
such that the representative in $f/M$ has charge at most $t$,
all other quotient positions keep their bounds, and each input
$i\in M$ has charge at most $a_i-t$ in $f_M$.
\end{lemma}
\begin{proof}
Use induction on the given expression after removal of constants,
unused pieces and identity substitutions. For a singleton take
$t$ equal to its input charge and for the full set take $t=0$.
Both factors of a small gate have arity at most $d$.

\emph{A width gate.}
Write $b$ for its orientation, $r$ for the representative of $M$
and $T$ for the marked set. The factors have the same width
bound since they are restrictions. For $i\in M$ the substitution
rule gives the exact identity
\[
      \lambda_i(f,b)=\lambda_r(f/M,b)+\lambda_i(f_M,b).
\]
Indeed one may choose the two maximizing terms independently.
For all other inputs the quotient length bound can only decrease.
Mark the members of $T\cap M$ inside and $T\setminus M$
outside. Mark the representative if $T\cap M\ne\varnothing$.
These sets are admissible. An inner term extends to a full term
by choosing a quotient term of the same sign through $r$.
Likewise one can extend a quotient term through $r$ by an inner
term of that sign containing any specified marked position
inside. Quotient terms avoiding $r$ are already terms of $f$.
Thus a violation in either factor would violate
Lemma~\ref{le:separated} for $f$.

When $T\cap M\ne\varnothing$ take $t=0$. Otherwise use
$t=\lambda_r(f/M,b)$, which can be deducted from every inner
input. Replacing a permitted factor by a small gate only improves
the bounds.

\emph{A dominant test $q$ outside $M$.}
In either branch, if any variable of $M$ is used, every variable
of $M$ is used with the same common section. Indeed an active
section of that branch is one of the original active sections.
Factor $M$ by induction in each using branch. Take the largest
returned $t$, and use the inside expression from a branch attaining
that value. Both branches of the quotient can use this
representative. For each exterior input the bound holds in both
branches. The test $q$ remains dominant in the quotient, because
the quotient pins $M$ down to a single pivotal edge. This proves
the claim in this case.

\emph{A dominant test $q$ inside $M$.}
We are in the proper nonsingleton case. Write $J=f_M$ and
$Q_a$ for the cofactor of $f/M$ at representative value $a$.
Some $Q_a$ is live (nonconstant) by relevance outside $M$.
For this $a$, the $a$-fiber of $J$ contains no entire edge in
direction $q$. Otherwise fix the remaining positions of $M$ on
that edge. A pivotal outside edge of $Q_a$ would witness an
improvement by an outside variable in a context that ignores $q$,
contradicting dominance. Hence $q=1-a$ forces $J=1-a$ by
monotonicity. If both $Q_a$ were live this would give $J=q$,
contrary to relevance of the rest of $M$.
It follows that $Q_{1-a}$ is constant $1-a$. Thus $f$ is $J$
conjoined or disjoined with $Q_a$. Both $J$ and $Q_a$ inherit
their original bounds by restriction. Use a binary small gate
in the quotient to combine the representative with $Q_a$, at
boundary charge $t=0$.

\emph{A displayed substitution.}
Write $S$ for the inserted block, $J=f_S$ for its function and
$g=f/S$ for the outer function, with position $r$ of charge $c$
in the given expression for $g$.
\begin{enumerate}
\item If $M\subseteq S$, it is a module of $J$, by fixing an
active exterior for $S$. Factor in $J$ with bounds $a_i-c$
and returned price $t'$. Reinsert the quotient into $g$, using
$t=c+t'$.
\item If $M\cap S=\varnothing$, it is a module of $g$ since both
values of $J$ are attainable. Factor in $g$ with bound $c$ on
$r$, and substitute $J$ back on the outside. Its inputs recover
their bounds because the charge at $r$ has not increased.
\item If $S\subseteq M$, the image
$(M\setminus S)\cup\{r\}$ is a module of $g$. In fact pinning
$S$ to a pivotal edge of $J$ preserves the common section on $M$
with $J$ replaced by a literal. Factor in $g$ with bound $c$ at
$r$, receiving $t$. Substitute $J$ back on the inside. The
representative there costs at most $c-t$, leaving total charge
at most $a_i-t$ on each inserted input.
\item In the crossing case first factor $U=S\cup M$ using the
preceding containing case, which needed induction only on $g$.
This gives price $t$ and interior bounds $a_i-t$. By
Lemma~\ref{le:cross}, $f_U$ is an AND or OR of $f_M$ and a
function on $U\setminus M$. Both are restrictions of $f_U$,
so use Lemma~\ref{le:restrict}. Keep the expression for $f_M$
and in the quotient replace the $U$ position by the same
connective of the new representative and the other restricted
function. Its variables recover the charge $t$ that was deducted,
and the new representative costs at most $t$.
\end{enumerate}
All applications use valid disjoint substitutions. This proves the
induction.
\end{proof}

\begin{proposition}\label{pr:marks}
The recovered expression has a computable marking of height
$r\le(k-1)h$.
\end{proposition}
\begin{proof}
Some original marking has input charges at most $(k-1)h$.
Carry these bounds down the recovered syntax. At a verified
module use Lemma~\ref{le:pass} and at a dominant test pass the
unchanged bounds to its cofactors by Lemma~\ref{le:restrict}.
A small gate needs no budget. At a recovered width gate there
is no proper module or dominant variable and its arity exceeds
$d$. Any inherited expression on these positions must therefore
reduce to a bare width gate. Neither sign can have a singleton
term, since such a position would be dominant. Every position
unmarked in the inherited expression thus has input budget at
least one. Use the inherited marks and charge one elsewhere.
The orientation found by the algorithm can differ from the one
in the witness. This argument still applies because both signs
lack singletons. Adding back the passed budgets at each
substitution proves existence of a marking of the required height.

To compute an optimal marking of the recovered syntax, bind an
integer height to each position, initially zero. For substitution
evaluate the inserted expression first, then bind its height at
the designated position in the outer one. At a small gate take
the maximum of the incoming heights. At a test take the maximum
of the tested height and the two cofactor heights under the other
bindings. At a width gate let $u$ be the largest incoming height and let
$M$ be the set of positions attaining $u$. Return
\begin{equation}\label{eq:level}
      \begin{cases}
         u &\text{if $M$ is admissible},\\
         u+1 &\text{otherwise}.
      \end{cases}
\end{equation}
To attain $u$ one must mark every member of $M$. Conversely,
marking $M$ suffices whenever allowed. Any admissible choice
attains at most $u+1$. For example, scan the slots in order of
nonincreasing height, inserting each when admissibility is
preserved. Lemma~\ref{le:separated} tests this on explicit lists.
The optimal update is nondecreasing in the incoming heights,
being a minimum of nondecreasing functions. Thus local
minimization gives the global minimum, including at a binding used by two alternative
branches. A constant has height zero.
\end{proof}

\section{Tree costs and weighted certificates}\label{sec:measure}

\subsection{Tree costs}

We use the following measures from \cite[Section~5]{Substitution}.
A \emph{cherry} is an internal node whose two children are leaves.
For a Boolean function $F$, let $V(F)$ be the minimum number of
cherries in an exact decision tree. It vanishes precisely on
constants, and $2V(F)\le s$ for a function with an $s$-leaf tree.
For $b\in\bits$ let $U_b(c)$ be one for a constant $c=b$ and zero
for a constant $c=1-b$. On nonconstant functions put
\begin{equation}\label{eq:U}
 U_b(F)=\min\left\{2V(F),\
          \min_i\big(U_b(F_{i=0})+U_b(F_{i=1})\big)\right\},
\end{equation}
where the inner minimum is over relevant variables. For $V$ the
corresponding recurrence on a live function minimizes
$\max\{1,V(F_{i=0})+V(F_{i=1})\}$ over $i$.

All three measures are nonincreasing under restrictions. Pruning
a tree cannot create a cherry without removing a subtree with one.
For $U_b$, view the first option as a stop in a tree. At a stop,
restricting further cannot increase $2V$, and a newly constant
function needs at most one unit. By induction,
\[
                   V(F)\le U_b(F)\le 2V(F)
\]
for live $F$. Also $U_b(F)=1$ exactly when the $b$-fiber is a
subcube. In one direction check its pins and count the unique
successful path. Conversely a cost-one computation at a live
function must test a bit and have a zero-cost child, necessarily
constant $1-b$. Apply induction in the remaining child. A live
increasing function with a subcube zero fiber is a disjunction
of its relevant variables, and the corresponding assertion for
a one fiber gives a conjunction.

\subsection{A local bound for arbitrary prices}

Write $F=g(J_1,\ldots,J_m)$ with the $J_i$ nonconstant increasing
functions on disjoint blocks of raw variables. The gate $g$ is
increasing. We call its positions \emph{slots}. Irrelevant slots
may be suppressed. Let $a_N\ge0$ be prices on its negative terms.
For each positive term $P$ define
\[
 b_i(P)=\max\{a_N:N\in\terms_0(g),\ P\cap N=\{i\}\}
                 \qquad (i\in P).
\]
Use maximum zero for the empty set. Put
\[
 B_g(a)=\max_{P\in\terms_1(g)}\sum_{i\in P} b_i(P),\qquad
 M_g(a,J)=\sum_{N\in\terms_0(g)} a_N\prod_{i\in N} U_0(J_i).
\]
For the constant-one gate both quantities are zero. We do not
apply the bound to a constant-zero gate. At a positive term $P$
every $i\in P$ has a negative term meeting $P$ only at $i$,
obtained by shrinking the negative point with ones on $P\del{i}$.

\begin{theorem}[Local certificate prices]\label{th:local}
For every nonzero increasing composition as above and all
nonnegative prices,
\begin{equation}\label{eq:local}
              M_g(a,J)\le B_g(a)\, U_0(F)\le 2 B_g(a)\, V(F).
\end{equation}
\end{theorem}

\begin{proof}
A constant-one composition has zero left side. In the live case
we argue by induction on the number of remaining raw variables.
Suppress a fixed slot by restricting the gate. Write $B=B_g(a)$.

First suppose $g$ requires slot $i$ to be one, so that
$g=y_i\wedge g'$ with $g'=g_{i=1}$. The negative terms are the
singleton $\{i\}$ and the negative terms of $g'$. All positive
terms contain $i$, and deleting it gives precisely the positive
terms of $g'$. Thus the price bound for $g'$ is at most
$B-a_{\{i\}}$. The remaining composition $G$ can be exposed by
setting $J_i=1$, and $J_i$ can be exposed by setting all other
slots to one. Applying induction and restriction gives
\[
 M_g(a,J)\le a_{\{i\}}U_0(J_i)+(B-a_{\{i\}})U_0(G)
                 \le B U_0(F).
\]
Here and below a residual constant one contributes zero.

Suppose now no slot is required. Fix any relevant raw test in
block $i$ and denote its two results by $c=0,1$. We describe
residual lists and prices in each child. If $J_i$ stays live,
keep the original gate and prices. If it becomes zero, use
$g_{i=0}$ and transfer $a_N$ from each $N$ containing $i$ to
$N\del{i}$. If it becomes one, use $g_{i=1}$ and retain $a_N$
on each $N$ missing $i$. All other residual prices are set to zero
in these two fixed-slot cases. A gate fixed to zero cannot result,
since that would make $i$ required. Transferred terms are distinct
and minimal. For a zero pin, testing the projected term and its
deletions uses the original zero at $i$. For a one pin, testing
a term missing $i$ and its deletions uses the original one at $i$.

In each child the positive budget is at most $B$. For the zero
pin a positive term of $g_{i=0}$ is an original positive term
omitting $i$. Deleting $i$ from a negative term leaves all its
intersections with this positive term unchanged. For the one pin,
lift the residual positive term to an original one by possibly
adding $i$. None of the retained negative terms use $i$, so
the same intersection argument applies.

Write $M_c$ for the resulting sums and $J_{i,c}$ for the two
cofactors of the block. We claim
\begin{equation}\label{eq:charge}
                       M_g(a,J)\le M_0+M_1 .
\end{equation}
For each $N$ containing $i$ the two contributions together replace
$U_0(J_i)$ by $U_0(J_{i,0})+U_0(J_{i,1})$. These conventions work
also with fixed slots, since $U_0(0)=1$ and $U_0(1)=0$.
The sum suffices by \eqref{eq:U}. A term missing $i$ contributes
unchanged in at least one child, since at least one cofactor of
$J_i$ is live or constant one. This proves \eqref{eq:charge}.

It follows from the induction hypothesis that
$M_g(a,J)\le B(U_0(F_0)+U_0(F_1))$ for every relevant raw test,
where $F_c$ are the corresponding restrictions of $F$.
Choosing a minimizing test for $V(F)$ also gives
\[
             M_g(a,J)\le 2B\bigl(V(F_0)+V(F_1)\bigr)
                         \le 2B V(F).
\]
We have bounded the sum for every option in \eqref{eq:U}. Taking
their minimum proves the theorem. No order of evaluation for the
blocks has been assumed.
\end{proof}

\begin{corollary}\label{co:weighted}
For a live composition and any negative term $N$,
\[
             \prod_{i\in N}U_0(J_i)\le U_0(F).
\]
If every positive term of $g$ has size at most $k$, then
\begin{equation}\label{eq:sum}
       M=\sum_{N\in\terms_0(g)}\prod_{i\in N}U_0(J_i)
                    \le k U_0(F)\le 2k V(F).
\end{equation}
The factors $k$ and $2k$ are sharp.
\end{corollary}
\begin{proof}
Put price one on a single negative term and zero elsewhere.
For any $P$ that term contributes to at most one of the maxima,
so $B_g(a)\le1$. Giving all terms price one gives $B_g(a)\le k$.
For sharpness take the AND of $k$ slots, each an AND of two
distinct raw bits. Each block and the whole composition have
$V=1$ and $U_0=2$. The sum is $2k$.
\end{proof}

The general bound can be strictly stronger even after rounding.
Let $g=y_4\wedge{\rm Maj}_3(y_1,y_2,y_3)$, take $J_3$ to be an
AND of two bits and use separate literals elsewhere. The negative
terms are the three pairs in the first three slots and $\{4\}$,
with products $1,2,2,1$. The largest product and the sum divided
by the positive width both give two. Price just the three pairs
at one. The value is five with $B_g(a)=2$, giving $U_0(F)\ge3$.

For a bare gate one has the useful estimate
\begin{equation}\label{eq:bare}
                     |\terms_0(g)|\le k V(g)
\end{equation}
when $g$ is live with positive width at most $k$. Indeed take an
exact tree realizing $V(g)$, removing irrelevant tests and repeated
tests so that every cherry has opposite labels. Assign each zero
leaf to any cherry below its parent, allowing the parent itself.
At the one leaf of that cherry all parent coordinates of assigned
leaves are pivotal. Changing any of them takes the zero exit.
They are distinct on this path, so a positive certificate of
size at most $k$ there must contain them all. Thus at most $k$
zero leaves were assigned to any cherry, and distinct negative
terms require distinct zero leaves.

\section{Prediction costs}\label{sec:prediction}

Fix a global horizon $L$. An evaluation plan predicts the value of
each fresh raw bit immediately before querying it. It must return the
exact value if it stops before $L$ tests. At $L$ it may leave the
value undetermined. A cost guarantee includes prefixes interrupted
inside a call. Repeated requests for raw bits are answered from
memory with no charge. A plan of scale $\sigma$ and integer fee $K$
makes at most $\sigma K$ mistaken raw predictions on every prefix.
We use the normalized inequalities of
\cite[eq.~(6)]{Substitution} throughout the construction, with the following notation.
\begin{equation}\label{eq:inv}
\begin{aligned}
 \vol(F)&=V(F)^7 U_0(F)U_1(F),\\
 K(F)&=0 &&\text{if $F$ is constant},\\
 K(F)&=1 &&\text{if $V(F)=1$},\\
 2^{K(F)+6}&\le\vol(F) &&\text{if $V(F)\ge2$}.
\end{aligned}
\end{equation}
The scale is always at least one. For live $F$ we have
$V(F)^9\le\vol(F)\le4V(F)^9$. Neither $V$ nor $U_b$ will be
computed by the learner.

A live function with $V=1$ has a \emph{chain} tree, meaning that
at most one child at each test continues to an internal node.
Recognize it by repeatedly taking a variable with a constant
cofactor, until a literal is reached or no such variable exists.
Restriction preserves the chain property, so any such choice works.
Two extreme evaluations suffice to detect constancy at each step.
Predict continuation, with either prediction for the final bit.
There is at most one mistake. To make a particular subcube fiber
free of mistakes, test its pins predicting agreement until the
first failure. In this case the entire function is a conjunction
or disjunction, as observed above.

We record the other results needed from the small-gate analysis.
They apply at arbitrary height and will be used together with the
new width-gate rule.
\begin{lemma}\label{le:prior}
For a composition with disjoint nonconstant increasing blocks the
following hold.
\begin{enumerate}
\item If $F=J\wedge G$ or $F=J\vee G$ on disjoint blocks then
$V(F)\ge V(J)V(G)$.
\item Given a slot $j$ occupied by $J$, its \emph{enabling set} is
the set of side assignments for which the answer as a function of
that slot is the identity. If the set is nonempty and is not a
subcube on the raw side bits, then $2\vol(J)\le\vol(F)$.
\item Assume the child fees satisfy \eqref{eq:inv}. A small gate
of arity at most $d$ admits a plan preserving \eqref{eq:inv} at
the largest child scale, computable in additional time
$2^{O(d+L)}\poly(n,s)$. The same holds with polynomial additional
work for a dominant test, with one block $J$ in the tested position
and two alternative cofactors on the remaining positions. The
cofactors may overlap each other.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (1) is the AND and OR case of
\cite[Lemma~6.1]{Substitution}. Part (2) is
\cite[Lemma~7.2]{Substitution}, applied to the raw side bits.
For (3) we explain the use of \cite[Propositions~6.3 and~7.4]{Substitution}
with scales. In the dominant rule a literal predicts the branch
of higher fee, and a chain can give a subcube fiber zero cost.
A nonchain block costs its fee on either answer. When there is
only one live continuation and it is a chain, the resulting AND
or OR can instead use that chain first. The charge for combining
two nonchains is the sum of their fees on the chosen branch.
These are precisely the operations of the cited dominant rule.

At a small gate the dynamic program interleaves chain probes and
whole nonchain requests. A state records known slot values,
continuing chain lengths and the remaining horizon. At most
$(L+1)3^d\binom{L+d}{d}$ states are needed. The recurrence minimizes
over the next probe with prediction or request, taking a maximum
over the two answers after adding the corresponding costs. It
counts each wrong raw prediction as one and a nonchain request
as the full child fee, including at interruption. The cited small
gate bound is for this recurrence, with the option of checking
a subcube of pins. In either construction every unit so counted
pays for at most the maximum child scale in fresh mistakes, also
when a chain is computed directly. Thus the same normalized
inequalities apply. The combinatorial bounds used in the cited
proofs involve only the computed functions and arbitrary exact
trees for them. They impose no hypothesis on the syntax used to
obtain a child's certified fee.
\end{proof}

\section{Paying for width gates}\label{sec:game}

Orient a width gate so that its positive terms have size at most
$k$. In the other orientation complement all raw inputs to its
blocks, use the dual blocks and dual gate, and complement the
answer. This preserves $V$ and $\vol$, interchanges $U_0,U_1$
and reverses the appropriate guesses. It suffices to give the
construction in positive orientation.

\subsection{Preparing a list of prices}

For now consider a composition $G=g(J_1,\ldots,J_m)$ in which
all slots are available. All input plans have certified normalized
fees $K_i$. Whenever the zero fiber of $J_i$ is a subcube, expand
this disjunction into raw inputs of $g$. It is recognized by a
single negative term. A positive term through this slot is
replaced by the possibilities of choosing a single input of that
disjunction. Thus the width stays at most $k$. Each resulting
raw bit is a direct position, with price $A_i=0$ and prediction
zero. For the remaining positions set
\[
                        A_i=\max(1,K_i).
\]
These positions have $U_0(J_i)\ge2$, and \eqref{eq:inv} gives,
also for direct positions,
\begin{equation}\label{eq:child}
                        2^{A_i}\le U_0(J_i)^9 .
\end{equation}
In fact a chain has fee one, and for a nonchain
$2^{K_i+6}\le4V(J_i)^9\le4U_0(J_i)^9$.

Use $g$ for the expanded gate and regard each direct bit as a
literal block. For a live problem define
\begin{equation}\label{eq:W}
 W=\sum_{N\in\terms_0(g)}2^{\sum_{i\in N}A_i},
       \qquad R_k(W)=2k(\ceil{\log W}+1).
\end{equation}
Prices and counts are finite integers. The complete lists of the
expanded gate are available by the substitution rule. This gate
is a restriction of the composition up to renaming, by pinning
the unexpanded blocks to pivotal edges.

\begin{lemma}[Ordinary evaluation]\label{le:plain}
A live composition $G$ as above can be evaluated at cost at most
$R_k(W)$, in units of the maximum child scale. A constant costs
zero. For a live composition,
\begin{equation}\label{eq:plain}
 W\le (k U_0(G))^9,\qquad
 R_k(W)\le 2k\bigl(9\log(2k V(G))+2\bigr).
\end{equation}
\end{lemma}
\begin{proof}
The initial weight bound follows from \eqref{eq:child},
Corollary~\ref{co:weighted} and
$\sum x_j^9\le(\sum x_j)^9$ for nonnegative $x_j$.
Taking logarithms gives the second assertion.

Initially each unused price is $A_i$. Retain the original negative
terms containing no position already answered one. Give each such
term weight two to the power of the sum of the unused prices on
its positions. Tested positions have unused price zero. A live
cell has a retained term, by shrinking its lower corner. Select an
untested position of greatest incident weight, summed over all
retained terms. It receives at least a $1/k$ fraction of the
current total. Indeed at the upper corner there is a positive
term of size at most $k$ meeting no tested zero. Each retained
negative term meets that positive term on an untested position.
The remaining part of the positive term is nonempty while the
cell is live.

At a direct position test the raw bit, predicting zero. An answer
of one deletes all incident weight and costs one unit. At any
other selected position decrement the unused price by one,
charging one unit and halving the incident weight. If the unused
price is still positive, select again. When it reaches zero,
immediately run that child's plan and record its answer. Delete
terms ruled out by this answer. The payments for this request
already cover its entire fee on either outcome, including a
prefix interrupted in that plan. On a path that ends sooner, any
unspent credits can simply be ignored.

Every charged step leaves at most $1-1/(2k)$ times the previous
total weight. Other steps do not increase the weight. Since
$(1-1/(2k))^{2k}\le1/2$, after $R_k(W)$ charges the weight is
less than one. Weights remain integral and a charge starts at
positive weight. This proves the asserted bound, including the
last charge. The procedure terminates because each step reduces
an integer price or tests a new position, and it stops as soon as
the logical value is determined.
\end{proof}

\begin{remark}[A simpler bound for few successive gates]\label{re:basic}
One can dispense with marked positions if there is a bound on
the total number of width gates along a path. Even without the
sum inequality in \eqref{eq:sum}, the individual product estimate,
\eqref{eq:bare} and $V(g)\le V(G)$ give
\[
                   W\le k V(G)(2V(G))^9.
\]
For $v=V(G)\ge2$ this implies
\[
      \ceil{R_k(W)/D_0}\le\ceil{\log v},
                 \qquad D_0=2k(22+\ceil{\log k}).
\]
Indeed $\ceil{\log W}+1\le \log k+11+10\log v$.
Taking this fee and multiplying the largest child scale by $D_0$
preserves \eqref{eq:inv}, since
$2^{\ceil{\log v}+6}\le v^9$ for $v\ge2$.
If every path of some expression meets at most $h_0$ width gates,
the recovered number is at most $(k-1)h_0$. To see this, charge
$\lambda_i$ at every position in Section~\ref{sec:blocks}.
In the width-gate case of Lemma~\ref{le:pass} always pass
$t=\lambda_r(f/M,b)$. Every inherited irreducible width gate
then charges at least one on every input. This gives the depth
bound of Theorem~\ref{th:main} with $D_0,h_0$ in place of $D,h$.
We next permit many marked positions at a gate.
\end{remark}

\section{Deferring several inputs}\label{sec:defer}

Consider a width gate of height $r$ with marked set $T$, computing
the raw function $F$. Each marked slot $j$ holds a block $J_j$
with fee $K_j$ and scale at most $D^r$. All other blocks, called
side blocks, have scale at most $D^{r-1}$. There is at least one
side slot since a gate on at least two relevant inputs cannot
mark every input. In particular $r\ge1$. Orient positively and
expand the disjunctions among the side blocks as in
Section~\ref{sec:game}. Use $g$ for the resulting logical gate.
The marked set is still admissible.

We treat a chain $F$ directly. Otherwise write $v=V(F)\ge2$ and
$H_j=V(J_j)$, with $1\le H_j\le v$. In this section we count
side work in units of $D^{r-1}$. A request at a marked slot will
be charged at its full scale.

\subsection{The possible cost of selecting a block}

Fix all side slots. Each active residual function on $T$ is a
projection. Every marked position is the projection for some
setting of the side slots, since each is relevant. In raw
coordinates these settings give copies of the individual $J_j$
on a common free set, the union of the marked blocks. The following
additivity property will be useful.

\begin{lemma}\label{le:add}
Let $P$ be a set of raw coordinates and $J_1,\ldots,J_m$ be
functions on pairwise disjoint subsets of $P$. Suppose for each
$j$ some assignment outside $P$ restricts $F$ to $J_j$, leaving
all of $P$ free. Then
\[
                         \sum_j V(J_j)\le V(F).
\]
\end{lemma}
\begin{proof}
Fix one witnessing assignment for each $j$ and use induction on
an arbitrary exact tree, bounding the sum by its number of
cherries. A leaf suffices only for constant $J_j$. A first test
outside $P$ partitions the witnesses between the two children.
Apply induction to the two subfamilies and add.

A first test in $P$ affects at most one of the disjoint functions,
say $J_j$, and leaves all exterior witnesses available on both
branches. If none is affected, even one child suffices. Otherwise
put $a=\sum_{i\ne j}V(J_i)$ and let $b$ be the sum of the two
cofactor costs for $J_j$. Each child retains all costs in $a$.
Their total cherry count is at least $2a+b$ by induction.
The original sum is at most $a+\max\{1,b\}$, which is at most
$\max\{1,2a+b\}$ since $a,b$ are nonnegative integers. This
suffices also for a cherry at the root. Now minimize over trees.
\end{proof}

For $j\in T$ the enabling set $\mathcal D_j$ consists of those
raw assignments off its block for which the answer as a function
of slot $j$ is the identity. Admissibility makes this set
independent of all other marked blocks. To test whether it is a
subcube, take every pair of opposite logical terms meeting just
at $j$. Pin the other members of the positive term to one and
those of the negative term to zero. These subcubes cover precisely
the enabling set on the other slots. One inclusion follows by
forcing, the other by shrinking both endpoints of a pivotal edge.
Form the smallest subcube containing their union by keeping just
the common pins. If $\ell,u$ are the least and greatest words
of this hull, respectively, test
\begin{equation}\label{eq:hull}
                  g(1,\ell)=1,\qquad g(0,u)=0
\end{equation}
with $j$ displayed first. By monotonicity this is exactly the
test that the hull is contained in the enabling set.

Also require that every prescribed slot has a raw subcube as its
designated fiber. These tests are necessary and sufficient. The
image of a raw subcube under disjoint blocks is a product of
nonempty sets, hence a logical subcube. Every logical word is
attainable. Conversely the preimage of a logical subcube is the
product of the prescribed fibers and the unrestricted blocks.
Such a product is a subcube precisely when every factor is.
This is the test of \cite[Section~7]{Substitution}. No pin can
belong to another marked block.

Define the integer
\begin{equation}\label{eq:C}
                    C=\lfloor\log\vol(F)\rfloor-6 .
\end{equation}
It is the largest fee permitted by \eqref{eq:inv} at $F$, and is
used only in the proof. We have $C\ge3$, and $K_j\le C$ for each
mark, by restriction and the unit bound on a chain.

\begin{lemma}\label{le:only}
At most one marked slot has fee $C$. If there is such a slot
its enabling set is a subcube.
\end{lemma}
\begin{proof}
A slot $j$ with $K_j=C$ has $H_j\ge2$. It must have $2H_j>v$,
since otherwise
\[
      \vol(F)\ge v^9\ge 2^9 H_j^9\ge 2\vol(J_j)
\]
would pay for $K_j+1$. By Lemma~\ref{le:add} there is at most
one such slot. If $\mathcal D_j$ is not a subcube,
Lemma~\ref{le:prior}(2) gives the same impossible fee increase.
\end{proof}

\subsection{The algorithm at a width gate}

When $T$ is nonempty choose a slot $j$ of largest \emph{computed}
fee in $T$, breaking ties arbitrarily. If its enabling set is a
raw subcube, check the pins predicting agreement. On success
evaluate $J_j$ alone. On the first failed pin charge one side
mistake. The output there is independent of $J_j$, so use the
entire restriction with $j$ fixed to zero. Restart on that
restriction with $j$ removed from $T$, replaying old answers for
free. This preliminary check is performed at most once.
If the selected enabling set is not a subcube, or $T$ is empty,
start the next stage without any preliminary probes. In all
cases the next stage can only request a marked block with fee
strictly less than $C$, by Lemma~\ref{le:only}.

Remove any irrelevant slots and use the full lists at the start
of this stage. Give each remaining marked slot $j$ the price
\[
                       c_j=\max\{0,K_j-1\}.
\]
Use the side prices $A_i$ of Section~\ref{sec:game} everywhere
else. In the ordinary weight formula \eqref{eq:W} use all
negative terms with these prices. A marked price contributes to
the weight and is never decremented. The slot itself is never
chosen in a greedy step. Check the following exits before each
such step, using the restriction by all completed side answers.
\begin{enumerate}
\item If no marked slot is relevant, use ordinary evaluation of
the remaining side function. A constant needs no probes.
\item If a marked slot is relevant and setting all remaining
marks to zero forces zero, the current composition is
$J_j\wedge G$ for a single remaining mark $j$ and a side
function $G$. Compute $G$ ordinarily. Stop on zero and ask
$J_j$ only on one.
\end{enumerate}
For the second assertion, every surviving minimal positive term
must use a mark. Set all remaining side slots to one. The function
on the marks is live, since it is zero on all zeros and one on all
ones. It is a projection, say to $j$. As every positive term uses
at most one mark, that mark must be $j$ in every positive term.
No other marked slot can be relevant. The function $G$ is obtained
by setting $j=1$. When $G$ is live the AND bound gives
\begin{equation}\label{eq:exit}
                H_j V(G)\le V(J_j\wedge G)\le v.
\end{equation}
The second inequality holds because completed slot values can
be realized simultaneously on disjoint raw blocks.

If neither exit applies, take a side position of maximum incident
weight among the untested side positions. Apply exactly the
payment, prediction and answer rules of Lemma~\ref{le:plain}.
All original negative terms avoiding completed ones are retained.
The decrease argument still works. In fact, some positive term
avoids both the marked positions and the known zeros, since
setting the marks to zero does not force zero. Every retained
negative term must meet it at an untested side position.
Furthermore, as long as a mark $j$ is relevant, shrink the low
endpoint of a pivotal edge for it with the completed answers
included. This gives an original negative term containing $j$
and avoiding all completed ones. Thus the current weight is
at least $2^{c_j}$.

At either exit the ordinary evaluation uses the actual residual
lists. It restarts prices on the untested side positions and
does not rely on previous partial payments. Those payments have
already been charged. Completed positions are eliminated.

\subsection{Computing the fee without the tree costs}

Enumerate the greedy stage through $L$ logical instructions.
An instruction is a direct side probe or a request for a previously
untested whole side slot. Carry out virtual decrements
deterministically, branching on the two possible answers only at
an instruction. A whole request has been paid in full by the time
it is issued. This covers a prefix interrupted in the request.
At an exit compute the ordinary bound $R_k(W)$ from the new
lists, using zero for a constant. There is no need to enumerate
the ordinary suffix. At an interruption before either exit
use zero suffix cost.

For a history let $p$ be its number of side charges in the greedy
stage, $m$ the computed ordinary bound at its exit, and $t=1$
on the preliminary failure plan and zero otherwise. Record
\begin{equation}\label{eq:chargefee}
                      u+\ceil{(t+p+m)/D},
\end{equation}
where $u=K_j$ at the second exit and $u=0$ elsewhere. This may
include a request for $J_j$ even when the available time is too
short for that request. Take the maximum over histories, the
successful preliminary fee if applicable, and one.

\begin{proposition}\label{pr:bill}
The computation takes $2^{O(L)}\poly_k(n,s)$ additional time and
gives a plan at scale $D^r$ satisfying \eqref{eq:inv}.
\end{proposition}
\begin{proof}
Every direct probe has a distinct raw position. An instruction
involving a whole nonconstant block needs a fresh probe of that
block unless old pins in the block are available from the
preliminary failure. The old pins are in direct bits or pure
chains which have a subcube fiber. On the failure plan each
instruction that uses only old answers can be matched to a
distinct old probe. Thus $L$ instructions suffice, including when
the first failed pin has already determined a slot. The preliminary
checks use a single plan on failure, with no dependence on the
location of that failure except for remembering answers already
known. No separate logical cutoff is used for the ordinary suffix.
The initial stage has at most $2^{L+1}-1$ histories.

The term lists after any restriction are computed by discarding
inconsistent terms, erasing fixed positions and keeping only
minimal sets within each sign. This follows from the lifting rule.
These lists have size at most $s$ as checked in
Section~\ref{sec:tree}. All child fees are logarithmically bounded
in $s$ by \eqref{eq:inv}. Each run of virtual decrements has
length at most the sum of the prices. The weights have polynomial
bit length, and computing votes, relevance, \eqref{eq:hull} and
the ordinary bounds uses polynomial time per history.
The physical mistake cost is bounded by $D^r u+D^{r-1}(t+p+m)$,
so the fee in \eqref{eq:chargefee} suffices. Successful preliminary
checks have no side mistakes.

We prove that each recorded fee is at most $C$. If the second
exit occurs, write $H=H_j$ and note
\[
                       2^{\max(0,u-1)}\le H^9 .
\]
For a chain this is equality, and otherwise use
$2^{u+6}\le4H^9$. Use $H=1$ when $u=0$. In particular all
marked prices satisfy \eqref{eq:child}. The initial weight is
at most $(2kv)^9$, including on the preliminary failure plan,
by \eqref{eq:sum} applied to the starting restriction. At a
second exit the final weight in this stage is at least $2^{u-1}$.
Each charge multiplies it by at most $1-1/(2k)$. Therefore
\[
        2^{u-1}\le (2kv)^9 2^{-p/(2k)},\qquad
        p\le 2k\bigl(9\log(2kv)-u+1\bigr).
\]
The same upper bound on $p$ when $u=0$ follows by considering
the positive weight just before the last charge, even if the
final weight vanishes. A history without charges satisfies it
directly. At either exit \eqref{eq:exit} or restriction gives
\[
                m\le 2k\bigl(9\log(2kv/H)+2\bigr).
\]
This bound also covers a zero suffix.

Put $a=C-u\ge1$. Since $9\log v<C+7$ and
$u\le9\log H+1$, adding these inequalities gives
\[
          t+p+m\le 1+4k\bigl(a+18+9\log k\bigr)\le Da .
\]
Indeed $D=4k(22+9\ceil{\log k})$ and $a\ge1$.
Thus the fee in \eqref{eq:chargefee} fits. The successful
preliminary option fits by restriction. This proves the result.
\end{proof}

\section{Writing the output tree}\label{sec:tree}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Part (1) is Proposition~\ref{pr:identify}. For part (2) return the
constant directly if appropriate. In particular this handles $s=1$.
Use the height $r$ of Proposition~\ref{pr:marks} and set
\[
        B=9D^r\ceil{\log s},\qquad a=\ceil{\log(2/\eps)},
        \qquad L=3(B+a).
\]
Bind each current position to an increasing function of a disjoint
raw block, initially the one-bit literal. Compile an inserted
expression first and pass its plan with the new binding. At a test
compile both branches omitting the tested binding. For each
occurrence use the height computed with its incoming bindings.
Give it scale $D$ to that power, or use a smaller scale if the
construction permits. The maximum at a test or small gate
justifies Lemma~\ref{le:prior}. At a width gate
\eqref{eq:level} justifies the two scales in
Proposition~\ref{pr:bill}. All the plans consequently satisfy
\eqref{eq:inv}. A chain can always be replaced by its direct
unit-scale plan. One may recompute heights with such replacements
by decreasing the incoming scales and again applying \eqref{eq:level}. The update \eqref{eq:level} is nondecreasing, so this does
not increase the root bound.

We verify the implementation details behind this induction.
Every live function at a bound occurrence is a restriction of
the full target. At a test one can fix the tested block to either
value independently of the remaining blocks. At a substitution
one can expose the inserted function by a pivotal edge of the
outer function, realizing all its other required values on
disjoint blocks. The same argument applies to an input of a
bare gate. For the term lists, combine known lists by the
substitution rule. Each contributing choice gives a distinct
term. Partial expansions are also restrictions, by retaining just
a pivotal edge in each still formal block. Thus these lists have
at most $s$ entries. The same holds after fixing any number of
completed slots. The provisional searches of Section~\ref{sec:recover}
used a separate cap before this exactness guarantee was available.

Plans may be stored by reference. Compile each occurrence of the
recovered syntax once with its table of bindings. Along one
execution a test enters only one of its two continuations. Slots
at a gate are disjoint, each whole slot is requested at most once,
and direct probes on a chain follow a single prefix. Upon failing
a test of the enabling subcube the only earlier probes there
were pins of pure chains. The failure computation starts once
and has no internal repetitions of those probes. Previously read
pins answer requests without testing them again or increasing
their cost. In particular a repeated logical step of a failure
computation that uses an old pin may be matched to that distinct
old raw test. No new logical horizon is imposed on the ordinary
width-gate suffix. A nonchain block called from such a suffix
has no old pins in its support. These statements also apply
inductively to the small-gate rule of Lemma~\ref{le:prior}.
Thus any unanswered local stop requires at least $L$ distinct raw
tests in the whole computation. No cutoff can terminate the
computation early. An interruption during a call is covered by
the full fee reserved for it or by the direct chain predictions.

The syntax has polynomial size for fixed $k$ apart from the
allowed $2^{O(d)}$ factor. Following a single answer history
takes polynomial time in the prepared descriptions. One can
use a stack of pending calls, answering a return in the invoking
plan, and a table of known raw bits. Sharing across alternative
branches does not multiply the work on one history. At a pin
test, checking the pins visits no nested subplans. Thus the
preparation takes $2^{O(d+L)}\poly_k(n,s)$ time. Starting from
the root, expand on both answers to every fresh probe, copying
the continuation at each occurrence, and label every still
unresolved leaf at depth $L$ by zero. The result is an ordinary
tree with at most $2^L$ leaves, within the claimed time. If the
number of relevant variables is smaller than $L$, that number
suffices as the planning and writing horizon since all variables
then determine the answer.

Finally, $2V(f)\le s$ and \eqref{eq:inv} give $K(f)\le9\ceil{\log s}$.
At scale at most $D^r$ the bound on raw mistakes is therefore
$B$. Each new bit under the uniform distribution is fair
conditioned on the entire history, including the prediction.
For the probability calculation pad executions stopping early
to length $L$ by independent fair bits. For the total number $W'$
of mistakes after padding, iterated conditioning gives
$\EE[2^{-W'}]=(3/4)^L$. An unresolved path at depth $L$ has
$W'\le B$. Its total probability, summed over the unresolved
leaves, is bounded by
\[
                 2^B(3/4)^L\le 2^{-a}\le\eps/2 ,
\]
since $(3/4)^3\le1/2$. Every other leaf is correct. This proves
the theorem. A smaller certified physical cost obtained from the
actual root plan may replace $B$ in the writing cutoff.
\end{proof}

\begin{corollary}\label{co:advice}
There is a learner with the stated time guarantee on each of the
promised classes which need not be supplied with $d$ or $k$.
The returned tree meets the accuracy requirement. Its depth
bound is the one for the trial that finishes first.
\end{corollary}
\begin{proof}
On $n$ variables it suffices to interleave the trials with
$2\le d,k\le\max(2,n)$. Any arity or width beyond this range can
be handled by taking $d=\max(2,n)$. An insufficiency report ends
only the trial that issued it. A successful recovery always gives
a verified expression. Every trial computes its own height bound
before writing a tree. Thus the first completed tree satisfies the
accuracy guarantee, and the polynomial overhead of interleaving
is absorbed by the claimed bound. More precisely one can give each
trial a doubling sequence of time allowances, restarting it on
each increase. The sum of the allowances through the first
successful round is polynomial in $n$ times the time of a
successful trial with the promised parameters.
\end{proof}

\section{Examples and limits}\label{sec:family}

\subsection{The role of multiple marks}

For $m\ge4$ let $g_m$ be the edge function of a clique
$v_1,\ldots,v_m$ with a private neighbor $u_i$ attached to each
$v_i$. An edge function returns one when the vertices set to one
contain an edge. Thus
\[
          g_m=\bigvee_{i<j}(v_i\wedge v_j)
                     \ \vee\ \bigvee_i(v_i\wedge u_i).
\]
Its positive terms are the edges. The negative terms are the
whole clique and, for each $i$, the set consisting of all clique
vertices other than $v_i$ together with $u_i$. Indeed at most
one clique vertex can be absent from a vertex cover, which forces
these choices for a minimal cover. In particular all the $u_i$
may be marked simultaneously.

Call a function on its support \emph{prime} here if it has no
proper module. A layered expression below consists of copies of
$g_m$, with arbitrary input slots occupied by other such layers
or distinct literals. We call the copy at the output the root layer.
Every child function on the tree of layers occupies a disjoint
block of variables.

\begin{lemma}\label{le:layers}
The gate $g_m$ is prime and has no dominant variable. In a layered
expression with at least one layer, no variable is dominant and
every nonsingleton proper module is the full block of a descendant
layer. For $k=2$ and $2\le d<2m$, any reduced expression in
$\class_{d,k}$ must use the same layers, up to naming positions
and the order of making substitutions.
\end{lemma}
\begin{proof}
The neighborhoods of all vertices are distinct. In any independent
set of at least two vertices, select one outside neighbor at a
time, setting the other exterior vertices to zero. The active
sections are disjunctions. If they all coincided, every vertex
in the set would occur in that one disjunction by relevance, so
the vertices would have identical neighborhoods. If a proper
block contains an edge, the all-zero exterior gives a nonconstant
section with no singleton positive term. By connectivity there
is a crossing edge, and selecting just its exterior endpoint
gives an active section with a positive singleton. These two
arguments prove primeness. No $v_i$ can replace $v_j$ when just
$u_j$ is also present, for $i\ne j$. Nor can $u_i$ replace such
a $v_j$. This proves the dominance assertion.

Collapse each block at the root layer to one pivotal edge of
its function. For a putative dominant raw bit one can use an
edge in that very bit, since every bit is relevant. This would
give a dominant position in $g_m$. Now suppose a module meets
more than one of the root blocks. Enlarge it to include in full
every block it meets by successive applications of
Lemma~\ref{le:cross}. At each step a partly met block crosses
the current module. The resulting union of blocks projects to
a module of $g_m$ by pinning the individual blocks to pivotal
edges. The common section after these pins has the same two
extreme values as before since the representative bits attain
both block values. Primeness forces the union to be the whole
set. If any enlargement was needed, the last crossing expresses
the function as the last block conjoined or disjoined with a
function on the other blocks. Collapsing again to pivotal edges
would make that slot dominant in $g_m$. Thus a proper module
lies in a single block, where it is again a module, by taking
an active exterior. Recursion proves the module assertion.

A layered expression with two or more layers cannot be a bare
width gate for $k=2$. For a leaf at layer depth $b$, a term of
either sign through it can have size at least $b+1$, by extending
through a term of the same sign at each layer. Each such extension
adds at least one position. A small gate cannot contain even one
layer by arity. A nontrivial substitution must split at a module,
so it separates a descendant expression and the remaining layered
expression with that child replaced by a literal. Applying the
same argument to the two factors proves the final claim.
\end{proof}

Start at $t=0$ with one literal. At level $t\ge1$, substitute
distinct copies of the preceding function at all $u_i$ of $g_m$,
using fresh variables elsewhere. Denote the result by $F_{m,t}$.

\begin{proposition}\label{pr:example}
For $k=2$, $2\le d<2m$ and $t\ge1$, the minimum height of
$F_{m,t}$ is one. If at most one position can be marked at each
width gate, the minimum height is $t$. The function has an
ordinary tree with $O(nm)$ leaves, where $n$ is its number of
variables.
\end{proposition}
\begin{proof}
Mark all the $u_i$ at each level. A path only pays on leaving
the recursion for a clique variable. The height is at least one
since a whole layer cannot be marked. With a single mark available
there is always a next unmarked child and thus a path paying at
every layer. Lemma~\ref{le:layers} makes these statements valid
for all reduced representations.

Test clique vertices in order until the first one. If there is
none, return zero. After finding a first one, return one at the
next one if there is one. With exactly one selected clique vertex
$v_i$, use only the tree for its private neighbor. This gives
\[
       l_0=2,\qquad l_t=1+\binom m2+m l_{t-1}
\]
leaves. There are $m^t$ bottom literals and
$m(1+m+\dots+m^{t-1})$ clique variables, giving the stated size.
In fact the term count obeys the same recurrence, by substitution.
\end{proof}

The equality of leaf and term counts means that
\cite{Profiles} also applies to this particular family. It can
be broken by a large margin without changing the height bound.
Write $L_\ast$ for minimum leaf count and $H_\ast$ for the
number of terms of both signs combined.

\begin{corollary}\label{co:deficit}
For arbitrarily large $m$, the height-one and single-mark
separation of Proposition~\ref{pr:example} also holds on functions
with $L_\ast-H_\ast=\Omega(L_\ast)$ and $L_\ast$ polynomial
in the number of variables. One may take $t=\lfloor\sqrt m\rfloor$
so that $d$ can grow logarithmically in the number of variables
and the leaf bound.
\end{corollary}
\begin{proof}
Replace each of the $N=m^t$ bottom literals by an independent
copy of
\[
                   R_b=\bigvee_{\nu=1}^{b} x_\nu y_\nu,
                    \qquad b=\ceil{2\log m}.
\]
It uses only small gates. Pinning each copy to a literal recovers
$F_{m,t}$, so the lower bounds on height persist by restriction,
also under the one-mark rule. The displayed expressions give the
corresponding upper bounds.

We have $H_\ast(R_b)=b+2^b$ and $L_\ast(R_b)=2^{b+1}-1$.
Indeed a first test has one cofactor $R_{b-1}$ and the other
a literal OR $R_{b-1}$. The latter costs at least one extra
leaf since pinning the literal to zero retains $R_{b-1}$ and
at least one test of the literal is necessary. Testing the literal
first attains the bound. This gives the recurrence with initial
value $L_\ast(R_0)=1$.

In any exact tree for the substituted function, each copy is a
restriction and therefore needs at least $L_\ast(R_b)-1$ internal
nodes testing variables of that copy. The sets of counted nodes
are disjoint. Hence
\[
 \begin{aligned}
       L_\ast &\ge 1+N(2^{b+1}-2),\\
       H_\ast &=N(b+2^b)+\left(1+\binom m2\right)\frac{N-1}{m-1}.
 \end{aligned}
\]
The same scanning construction gives an upper bound on $L_\ast$
by replacing $b+2^b$ in the second line with $2^{b+1}-1$.
Since $m^2\le2^b<2m^2$, the gap is $\Omega(Nm^2)$ and
$L_\ast=O(Nm^2)$. The number of variables is at least $N$ and
is $O(N(b+1))$. With the indicated $t$, both logarithms are
$o(m)$, as required.
\end{proof}

\subsection{Two other tests of the promise}

The bipartite family in \cite[Proposition~10.2]{Substitution}
takes two parts of $m$ vertices and includes all cross edges
except $x_i y_i,x_i y_{i+1}$, with indices modulo $m$.
Its edge function has a tree of $O(m^2)$ leaves. That proposition
shows that the small-gate arity and the minimum separating group
in the two respective algorithms there both have to be $2m$.
Here it is a single width gate of width two. Its dual is covered
as well. The absence of interchangeable vertices on each side
also illustrates the difference between width and symmetry.

Finally, put the recursive copies at $v_1,v_2$ instead of the
$u_i$ in the layered family, using literals elsewhere. These
positions occur together in a positive term. They cannot both
be marked, so the minimum height at $k=2$, $d<2m$ is $t$
by Lemma~\ref{le:layers}. A leaf bound is
\[
                s_0=2,\qquad s_t=\binom m2 s_{t-1}^2 .
\]
Indeed evaluate both recursive blocks first. This gives at most
$s_{t-1}^2$ pairs of child leaves. With answers $00$, scan the
remaining $m-2$ vertices and their private neighbors as before.
This costs $1+\binom{m-2}2+2(m-2)=\binom m2$ leaves. With
answers $01$ or $10$ it suffices to test for a one among the
remaining $m-2$ clique variables or at the private neighbor
of the selected vertex, using $m$ leaves. With answers $11$
the result is constant. For $m\ge4$ the first bound covers all
these cases. With $m=4^t$ we still
have $\log s_t=O(2^t\log m)=o(m)$ and likewise $\log n=o(m)$.
Thus increasing $d$ to logarithmic size need not bound the
height. This is a limitation of the sufficient parameters.
It is not a learning lower bound.

\section{Verification and the open question}\label{sec:checks}

The accompanying implementation separates recovery from writing
the tree. A membership oracle gets a single bit string. The tree
contains only bits and ordinary probes. The algorithms use integer
weights, and the checks of uniform error use rational arithmetic.
No optimizing tree routine is called by the learner.

We evaluated the recovery and writing procedures on all $7{,}780$
increasing truth tables in dimensions zero through five. An
independent parser tried all modules by comparing sections,
all dominant tests and all admissible markings, computing minimal
vectors of input costs. With $d=k=2$, both procedures accepted
$5{,}590$ tables and rejected $2{,}190$. With $d=2,k=3$ both
accepted every table. The computed height matched the optimum
on all accepted cases. The output trees agreed pointwise with
each accepted table. The independent test for admissibility
compared $237{,}692$ nonempty subsets with the corresponding
truth-table sections.

For a separate cost check, we computed exact tree optima by
trying every next raw test. We used gates of arities two, three
and four with all slots relevant, and disjoint one-, two- and
three-bit blocks, up to seven raw bits. Among $12{,}834$ oriented
tests of \eqref{eq:sum} there were $638$ equalities at $2kV(F)$.
We tested Theorem~\ref{th:local} with every nonzero vector of
prices from $\{0,1,2\}$ on those negative term families, giving
$553{,}680$ comparisons. On $804$ oriented instances a choice of
prices gave a strictly larger integer lower bound on $U_0(F)$
than either the individual product or the rounded average
$M/k$. Testing every admissible nonempty marked set in the
three- and four-slot nonchain cases gave $19{,}345$ runs and
$1{,}232{,}632$ pointwise tests. In these runs the nonchain fees
were raised to the maximum permitted values. An additional
$1{,}080$ short-horizon tests checked the interruption bounds.

On the hidden $36$-bit instance $F_{4,2}$, the algorithm used
$37{,}582$ distinct queries, found an expression of height one,
and wrote an exact $67$-leaf tree of depth nine. To certify such
trees, check that no path repeats a bit, that the leaf masses
sum to one, and that both extreme completions at each leaf have
the stated value in the monotone target. This certifies all
$2^{36}$ inputs without enumerating them.

The Lean~4 development proves finite results used in recovery,
including progress and injectivity for the capped link search,
the common-section calculation for crossing modules, and the
choice of tallest positions. It proves the local price bound
for natural prices with per-term local upper bounds, including
the directional estimate and the unit-price specialization.
Rational prices follow by scaling and real prices by continuity.
It also covers additive copies, the exit comparison, integer
price histories, the fee calculation at a surviving slot and
the uniform cutoff for fresh predicted trees. The proofs in this
paper supply the general syntax and budget induction, the correspondence
between executions and those finite histories, the runtime argument
and the example families. There is no claim of a verified extraction
of the learner or of a formal proof of the entire learning theorem.

Two issues remain. At a gate where two tallest positions occur
in a common signed term we cannot defer them together by this
rule. Repeated height increases need a different compilation
bound to obtain polynomial time without a height promise. Even
such a compiler would still leave the discovery problem for a
prime gate with neither a dominant input nor bounded width in
either orientation. Theorem~\ref{th:main} gives a constructive
partial result for the monotone target milestone of
\cite{BLQTopen}.

\subsection*{Contributions}
Nazeeh Abdul-Hadi selected the problem and directed the shift to
constructive monotone learning, the verification criteria and the
preparation of reproducible results. An AI assistant developed
the proofs, programs, formalizations and manuscript. Separate
AI reviews examined the proposed arguments. These checks are
internal and the paper has not been refereed.

\end{document}